\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=16pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo,microtype}
\usepackage{booktabs,array,tikz,caption,fancyhdr,titlesec}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\definecolor{ink}{HTML}{17364A}
\definecolor{accent}{HTML}{006962}
\definecolor{dimink}{HTML}{435968}
\hypersetup{colorlinks=true,citecolor=accent,linkcolor=ink,urlcolor=accent,
 pdftitle={A Conditional Route to P = NP via Independent Domination}, pdfauthor={Frank Vega},pdfsubject={Occurrence graph of maximum degree four, maximal independent sets and transfer of approximations}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textsc{doi}\,\nolinkurl{#1}}}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titlespacing*{\section}{0pt}{2ex plus .5ex minus .2ex}{.8ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\lean}[1]{{\urlstyle{tt}\nolinkurl{#1}}}
\newcommand{\card}[1]{\lvert #1\rvert}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{20}{24}\selectfont\bfseries\color{ink} A Conditional Route to P = NP via Independent Domination\par}
\vspace{8pt}
{\large Frank Vega\par}
\vspace{4pt}
{\small\itshape Dedicated to Juan Carlos\par}
\end{center}
\smallskip
\begin{quote}
\small\noindent\textbf{\color{ink}Abstract.}
We study the minimum independent dominating set problem on bipartite graphs of maximum degree \(\Delta\). A proper edge coloring with \(\Delta\) colors defines the occurrence graph \(B(G)\) of \(G\). It is bipartite and has maximum degree at most four, so every maximal independent set of \(B(G)\) is a 4-approximation. A decoder visits the vertices of \(G\) by decreasing number of occurrences in the chosen set and takes a vertex when it is independent of those already taken. It returns an independent dominating set of \(G\), and it returns \(D\) when the chosen set contains all occurrences of an independent dominating set \(D\). The algorithm computes the coloring, a maximal independent set of \(B(G)\) and its decoding. Let \(\delta\) be the constant of Chlebík and Chlebíková with \(2/5<\delta<1\), an additional hypothesis. If the algorithm returns a set of size less than \(\delta\Delta\,\gamma_i(G)\) for a large \(\Delta\), then P = NP. The Python package Yeshua implements the algorithm and runs in time \(O(nm+kn\log(kn))\) with \(k=\max(\Delta,3)\), where \(n\) and \(m\) are the numbers of vertices and edges of \(G\). On 241 bipartite test graphs it returned a minimum independent dominating set in 7 of the 140 instances with known optimum, with a median ratio of 1.548 and a maximum of 9.571.
\end{quote}

\section{Independent domination in bipartite graphs}\label{sec:intro}
Let \(G\) be a finite simple graph with \(n\) vertices. A set \(D\subseteq V(G)\) dominates \(G\) if every vertex is in \(D\) or has a neighbor in \(D\). It is independent if no two of its vertices are adjacent. An independent dominating set is a set that is both. Equivalently, it is a maximal independent set. Write \(\gamma_i(G)\) for the minimum size of an independent dominating set. The problem asks for an independent dominating set of size \(\gamma_i(G)\).

Table~\ref{tab:bounds} lists the known bounds on bipartite graphs. Every maximal independent set is an independent dominating set, and it has at most \(n\) vertices, so it approximates \(\gamma_i(G)\) within \(n\). On graphs of maximum degree \(\Delta\) it approximates \(\gamma_i(G)\) within \(\Delta\) (Lemma~\ref{lem:ratio}).

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}p{3.6cm}p{5.6cm}p{5cm}@{}}
\toprule
Bipartite subclass & NP-hardness (approximation lower bound) & Best known upper bound \\
\midrule
Unrestricted bipartite & \(n^{1-\varepsilon}\) for every \(\varepsilon>0\)~\cite{Compendium} & \(O(n)\), any maximal independent set \\
Chordal bipartite & NP-hard~\cite{DamaschkeMullerKratsch1990} & \(O(n)\), any maximal independent set \\
Maximum degree \(\Delta\) & \(\delta\Delta\) for a constant \(\delta>0\) and large \(\Delta\)~\cite{ChlebikDom2008} & \(\Delta\), any maximal independent set~\cite{ChlebikDom2008} \\
\bottomrule
\end{tabular}
\caption{Approximation of the minimum independent dominating set on bipartite graphs.}\label{tab:bounds}
\end{table}

\begin{theorem}[Chlebík and Chlebíková~\cite{ChlebikDom2008}, Theorem 5]\label{thm:hard}
There are constants \(\delta>0\) and \(\Delta_0\) such that for every \(\Delta\ge\Delta_0\) it is NP-hard to approximate the minimum independent dominating set within \(\delta\Delta\) on bipartite graphs of maximum degree at most \(\Delta\).
\end{theorem}

The goal is to reduce the problem on a bipartite graph \(G\) of maximum degree \(\Delta\) to a graph of maximum degree four, where a maximal independent set is a 4-approximation. Section~\ref{sec:occurrence} defines the occurrence graph \(B(G)\). Section~\ref{sec:ratio} proves the ratio. Section~\ref{sec:decoder} defines the decoder. Section~\ref{sec:transfer} states the algorithm and its consequence for P = NP. Section~\ref{sec:time} gives the running time of the Python implementation. Section~\ref{sec:exp} reports experiments with it. Section~\ref{sec:lean} lists the Lean~4 formalization.

\section{The occurrence graph}\label{sec:occurrence}
Let \(\Delta\ge3\) and let \(G\) be a graph with no loops and with a proper edge coloring by the colors \(0,1,\dots,\Delta-1\), that is, two edges with a common endpoint have different colors. A bipartite graph of maximum degree \(\Delta\) has such a coloring by K\H{o}nig's theorem~\cite{Konig1916}, and it is computed in polynomial time~\cite{ColeOstSchirra2001}. Take colors modulo \(\Delta\). The \emph{occurrence graph} \(B(G)\) has the vertices \((u,c)\) for every vertex \(u\) of \(G\) and every color \(c\), so \(\Delta n\) vertices. The vertex \((u,c)\) is an occurrence of \(u\). For every edge \(u-v\) of \(G\) of color \(j\), taken in either order, \(B(G)\) has the edges
\begin{enumerate}
\item[(a)] \((u,j)-(v,j)\);
\item[(b)] \((u,j+1)-(v,j)\);
\item[(c)] \((u,j-1)-(v,j-1)\).
\end{enumerate}

\begin{proposition}\label{prop:occurrence}
\begin{enumerate}
\item \(B(G)\) has no loops, and its vertices have degree at most \(4\).
\item If every vertex of \(G\) has an edge of each color, in particular if \(G\) is \(\Delta\)-regular, then every vertex of \(B(G)\) has degree exactly \(4\).
\item If \(G\) is bipartite, then \(B(G)\) is bipartite.
\item If \(G\) is bipartite with maximum degree at most \(\Delta\), then \(G\) has a proper edge coloring by \(\Delta\) colors, and for it \(B(G)\) is a loopless bipartite graph of maximum degree at most \(4\) with \(\Delta n\) vertices.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The edges (a), (b) and (c) join occurrences of the two endpoints of an edge of \(G\), which are different vertices, so there are no loops. Let \(w_i\) be the neighbor of \(u\) along the edge of color \(i\), when it exists. The vertex \((u,c)\) is adjacent to at most one vertex \((w_c,c)\) by (a); to at most one vertex \((w_{c-1},c-1)\) by (b), along the edge of color \(c-1\); to at most one vertex \((w_c,c+1)\) by (b), along the edge of color \(c\); and to at most one vertex \((w_{c+1},c)\) by (c), along the edge of color \(c+1\). Hence the degree is at most \(4\).

(2) The four vertices \((w_c,c)\), \((w_{c-1},c-1)\), \((w_c,c+1)\) and \((w_{c+1},c)\) are neighbors of \((u,c)\). They are different: \(c-1\), \(c\) and \(c+1\) are pairwise different because \(\Delta\ge3\), and \(w_c\ne w_{c+1}\) because the coloring is proper.

(3) Give \((u,c)\) the side of \(u\). Every edge of \(B(G)\) joins occurrences of the two endpoints of an edge of \(G\), so its endpoints have different sides.

(4) The coloring exists by K\H{o}nig's theorem, and the claim follows from (1) and (3).
\end{proof}

\section{Ratio four}\label{sec:ratio}
\begin{lemma}\label{lem:ratio}
Let \(H\) be a graph of maximum degree at most \(\Delta\), let \(M\) be an independent set and let \(S\) be a dominating set. Then \(\lvert M\rvert\le\Delta\lvert S\rvert\).
\end{lemma}

\begin{proof}
Every vertex of \(M\) is in \(S\) or has a neighbor in \(S\). A vertex \(s\in S\) is charged by itself when \(s\in M\), and by no neighbor, because \(M\) is independent. A vertex \(s\in S\setminus M\) is charged by at most its \(\Delta\) neighbors. So every vertex of \(S\) is charged at most \(\Delta\) times.
\end{proof}

\begin{corollary}\label{cor:four}
Every maximal independent set \(M\) of \(B(G)\) is an independent dominating set with \(\lvert M\rvert\le4\gamma_i(B(G))\). It is computed in linear time.
\end{corollary}

\begin{proof}
A maximal independent set is dominating. By Proposition~\ref{prop:occurrence} the graph \(B(G)\) has maximum degree at most \(4\), and Lemma~\ref{lem:ratio} applies with \(S\) a minimum independent dominating set. A greedy pass over the vertices computes \(M\).
\end{proof}

\section{The decoder}\label{sec:decoder}
Let \(G\) be a bipartite graph with a proper edge coloring by \(\Delta\ge3\) colors and let \(S\) be a set of vertices of \(B(G)\). The \emph{count} of a vertex \(v\) of \(G\) is the number of occurrences \((v,c)\) in \(S\). The decoder visits the vertices of \(G\) by decreasing count, in a fixed order among equal counts. It takes the vertex \(v\) when no neighbor of \(v\) was taken before. The taken set is \(T\). The sorting takes \(O(n\log n)\) time and the visit takes \(O(n+m)\) time.

\begin{theorem}\label{thm:decoder}
\begin{enumerate}
\item For every \(S\), the set \(T\) is an independent dominating set of \(G\).
\item Let \(D\) be an independent dominating set of \(G\) and let \(S\) be an independent set of \(B(G)\) that contains all occurrences of the vertices of \(D\). Then \(T=D\).
\item For every independent dominating set \(D\) of \(G\) there is an independent dominating set \(S\) of \(B(G)\) that contains all occurrences of the vertices of \(D\).
\end{enumerate}
\end{theorem}

\begin{proof}
(1) \(T\) is independent because a vertex is taken only when no neighbor was taken before. Let \(v\notin T\). When \(v\) was visited, a neighbor was already taken, so \(v\) has a neighbor in \(T\).

(2) Every vertex of \(D\) has count \(\Delta\). Let \(x\notin D\). Since \(D\) dominates, \(x\) has a neighbor \(w\in D\), and let \(j\) be the color of \(w-x\). By (a), (b) and (c), the occurrences \((x,j)\), \((x,j+1)\) and \((x,j-1)\) are adjacent to \((w,j)\), \((w,j)\) and \((w,j-1)\). These are in \(S\), and \(S\) is independent, so the three occurrences are not in \(S\). They are different because \(\Delta\ge3\). So \(x\) has count at most \(\Delta-3\). Hence the vertices of \(D\) are visited before all other vertices. A vertex of \(D\) has no neighbor in \(D\), so no neighbor was taken before it, and it is taken. Every other vertex has a neighbor in \(D\), which was taken before it, so it is not taken. Hence \(T=D\).

(3) By Proposition~\ref{prop:occurrence}, the edges of \(B(G)\) join occurrences of adjacent vertices of \(G\). So the occurrences of the vertices of \(D\) form an independent set of \(B(G)\), since \(D\) is independent. Extend it to a maximal independent set \(S\) of \(B(G)\). Then \(S\) is an independent dominating set.
\end{proof}

\section{The algorithm and P = NP}\label{sec:transfer}
Let \(G\) be bipartite with maximum degree at most \(\Delta\). The algorithm computes a proper edge coloring of \(G\) with \(\Delta\) colors in polynomial time, builds \(B(G)\), computes a maximal independent set \(M\) of \(B(G)\) and outputs the set \(P(M)\) returned by the decoder.

\begin{theorem}\label{thm:alg}
The set \(M\) is a 4-approximation of the minimum independent dominating set of \(B(G)\), the set \(P(M)\) is an independent dominating set of \(G\), and \(P(M)=D\) when \(M\) contains all the occurrences of an independent dominating set \(D\) of \(G\).
\end{theorem}

\begin{proof}
The first claim is Corollary~\ref{cor:four}, the other two are Theorem~\ref{thm:decoder}.
\end{proof}

\begin{theorem}\label{thm:pnp}
Let \(\delta\) and \(\Delta_0\) be the constants of Theorem~\ref{thm:hard}. Assume the additional hypothesis \(2/5<\delta<1\), and \(\Delta_0\ge3\). Suppose that for some \(\Delta\ge\Delta_0\) the algorithm of Theorem~\ref{thm:alg} (a maximal independent set \(M\) of \(B(G)\), which is a 4-approximation on \(B(G)\), and its decoding \(P(M)\)) returns, for every bipartite graph \(G\) of maximum degree at most \(\Delta\), an independent dominating set of size less than \(\delta\Delta\,\gamma_i(G)\). Then P = NP.
\end{theorem}

\begin{proof}
The algorithm runs in polynomial time, and \(M\) is a 4-approximation on \(B(G)\) by Theorem~\ref{thm:alg}. By Theorem~\ref{thm:hard} such an algorithm gives P = NP.
\end{proof}

\section{Running time of the Python implementation}\label{sec:time}
The algorithm of Theorem~\ref{thm:alg} is implemented in the Python package Yeshua, version 0.0.1~\cite{Vega2026YeshuaPyPI}.
Let \(G\) be a bipartite graph with \(n\) vertices, \(m\) edges and maximum degree \(\Delta\), and let \(k=\max(\Delta,3)\).
The implementation colors the edges with \(k\) colors, so \(B(G)\) has \(kn\) vertices and at most \(4m\) edges.
Running times are counted in the word RAM model with constant-time dictionary operations, and sorting is a comparison sort.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}p{1.2cm}p{7.4cm}p{4.2cm}@{}}
\toprule
Step & Computation (function of Yeshua) & Time \\
\midrule
1 & adjacency lists and loop removal (\lean{algorithm.\_clean\_graph}) & \(O(n+m)\) \\
2 & bipartition test (\lean{bipartite.two\_colouring}) & \(O(n+m)\) \\
3 & proper edge coloring (\lean{bipartite.edge\_colouring}) & \(O(nm)\) \\
4 & the occurrence graph \(B(G)\) (\lean{bipartite.occurrence\_graph}) & \(O(kn+m)\) \\
5 & maximal independent set \(M\) of \(B(G)\) (\lean{bipartite.maximal\_independent\_set}) & \(O(kn\log(kn)+m)\) \\
6 & counts of the vertices of \(G\) in \(M\) & \(O(kn)\) \\
7 & decoder (\lean{bipartite.decode}) & \(O(n\log n+m)\) \\
8 & verification of the output (\lean{algorithm.verify\_independent\_dominating\_set}) & \(O(n+m)\) \\
\bottomrule
\end{tabular}
\caption{Steps of \lean{algorithm.find\_independent\_dominating\_set} and their running times.}\label{tab:time}
\end{table}

\begin{theorem}\label{thm:time}
On a bipartite graph with \(n\) vertices, \(m\) edges and maximum degree \(\Delta\), the function \lean{find\_independent\_dominating\_set} of Yeshua runs in time \(O(nm+kn\log(kn))\) with \(k=\max(\Delta,3)\) and uses \(O(kn+m)\) space. It returns an independent dominating set. If \(\Delta\le\Delta_0\) for a constant \(\Delta_0\), the time is \(O(n^2)\).
\end{theorem}

\begin{proof}
Steps 1, 2 and 8 are single passes over the adjacency lists. Step 2 is a breadth-first search, and it rejects the graph when an edge joins two vertices of the same side.

Step 3 handles the edges one at a time. For the edge \(u-v\) it finds the smallest color \(a\) not used at \(u\) and the smallest color \(b\) not used at \(v\), which takes \(O(\Delta)\) time. If \(a\) is not used at \(v\), the edge gets the color \(a\). Otherwise the subgraph of the edges of colors \(a\) and \(b\) has maximum degree two, and \(v\) has no edge of color \(b\), so the component of \(v\) is a path starting at \(v\). This path does not reach \(u\), because \(G\) is bipartite and \(a\) is not used at \(u\). The path has fewer than \(n\) vertices. Exchanging the colors \(a\) and \(b\) on it takes \(O(n)\) time and frees \(a\) at \(v\), and the edge gets the color \(a\). So each edge takes \(O(\Delta+n)=O(n)\) time, and step 3 takes \(O(nm)\) time.

Step 4 creates \(kn\) lists and adds four edges for each of the \(m\) edges of \(G\), which takes \(O(kn+m)\) time. Step 5 sorts the \(kn\) vertices of \(B(G)\) by degree, and one pass takes \(O(kn+m)\) time, because \(B(G)\) has at most \(4m\) edges. Step 6 adds up \(k\) entries for each of the \(n\) vertices. Step 7 sorts the \(n\) vertices by count and index, and one pass over the adjacency lists follows.

The sum of the steps is \(O(nm+kn\log(kn))\). The adjacency lists use \(O(n+m)\) space and the dictionaries of step 3 use \(O(m)\) space. The graph \(B(G)\) uses \(O(kn+m)\) space.

The output is an independent dominating set by Theorem~\ref{thm:alg}, and step 8 checks it. If \(\Delta\le\Delta_0\), then \(k\le\max(\Delta_0,3)\) and \(m\le\Delta_0n/2\), so the time is \(O(n^2)\).
\end{proof}

\section{Experiments with the Python implementation}\label{sec:exp}
We ran Yeshua on 241 bipartite graphs with 64 to 2197 vertices. The script \lean{car/car_bipartite.py} of the repository generates the instances and writes \lean{car/results/car_bipartite.csv} with one row per instance.

The 16 families are random bipartite graphs with average degree 3, 6 and 20, balanced and with sides in ratio \(1{:}2\), random \(d\)-regular bipartite graphs with \(d\in\{3,4,8\}\), bipartite graphs with power-law degrees, bipartite double covers \(G\times K_2\) of random 3- and 5-regular graphs, a perfect matching plus random edges, random trees, paths, even cycles, 2D and 3D grids, grids with 30\% of the edges deleted, complete bipartite graphs, crown graphs, hypercubes and hypercubes with half of the edges. The instance \(K_{250,750}\) exceeded the limit of 600 seconds per instance and was skipped.

The reference value \(i(G)\) is the minimum size of an independent dominating set. It is computed by the mixed integer program that minimizes \(\sum_v x_v\) subject to \(x_v+\sum_{u\in N(v)}x_u\ge 1\) for every vertex \(v\), \(x_u+x_v\le 1\) for every edge \(u-v\), and \(x_v\in\{0,1\}\), solved by HiGHS with a limit of 60 seconds. For paths, even cycles, complete bipartite graphs and crown graphs the closed forms \(\lceil n/3\rceil\), \(\min(a,b)\) and 2 are also used. The value \(i(G)\) is never given to Yeshua.

The MILP proved optimality for 139 instances, and the closed form gave one more, so \(i(G)\) is known for 140 instances. For the other 101 instances the time limit was reached, and the dual bound \(L\) gives \(\lceil L\rceil\le i(G)\). The ratio of an instance is \(\card{D}/i(G)\), where \(D\) is the set returned by Yeshua. For the 101 instances without \(i(G)\), the ratio \(\card{D}/\lceil L\rceil\) is only an upper bound on \(\card{D}/i(G)\), and these instances are not counted in Table~\ref{tab:exp}.

\begin{table}[ht]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}p{5.2cm}rrrrrrr@{}}
\toprule
Family & Inst. & Known & Opt. & Max ratio & Mean ratio & \(\Delta\) & Time (s) \\
\midrule
2D grid & 5 & 2 & 0 & 1.830 & 1.790 & 4 & 0.08 \\
2D grid, 70\% edges kept & 13 & 12 & 0 & 1.567 & 1.494 & 4 & 0.15 \\
3D grid & 5 & 1 & 0 & 2.423 & 2.423 & 6 & 0.09 \\
complete bipartite & 3 & 3 & 3 & 1.000 & 1.000 & 375 & 4.20 \\
crown graph & 4 & 4 & 4 & 1.000 & 1.000 & 499 & 38.99 \\
double cover $G\times K_2$ of random regular & 26 & 6 & 0 & 1.500 & 1.437 & 5 & 0.42 \\
even cycle & 5 & 5 & 0 & 1.499 & 1.491 & 2 & 0.06 \\
hidden perfect matching + random edges & 26 & 18 & 0 & 2.000 & 1.640 & 14 & 0.49 \\
hypercube & 3 & 2 & 0 & 4.000 & 3.333 & 10 & 0.02 \\
hypercube, 50\% edges kept & 3 & 2 & 0 & 1.708 & 1.654 & 9 & 0.03 \\
path & 5 & 5 & 0 & 1.499 & 1.491 & 2 & 0.05 \\
power-law bipartite & 13 & 13 & 0 & 1.649 & 1.491 & 281 & 1.02 \\
random bipartite (1{:}2) & 39 & 21 & 0 & 9.571 & 3.459 & 49 & 1.31 \\
random bipartite (balanced) & 39 & 21 & 0 & 6.250 & 2.387 & 40 & 1.59 \\
random d-regular bipartite & 39 & 12 & 0 & 3.333 & 2.281 & 8 & 0.64 \\
random tree & 13 & 13 & 0 & 1.676 & 1.524 & 7 & 0.15 \\
\midrule
All & 241 & 140 & 7 & 9.571 & 2.023 & 499 & 49.29 \\
\bottomrule
\end{tabular}
\caption{Results of Yeshua by family. The column ``Known'' counts the instances with \(i(G)\) known, ``Opt.'' those with \(\card{D}=i(G)\), and \(\Delta\) is the largest maximum degree in the family. The columns ``Max ratio'' and ``Mean ratio'' use only the instances with \(i(G)\) known. The last column is the total running time of Yeshua.}\label{tab:exp}
\end{table}

Among the 140 instances with \(i(G)\) known, Yeshua returned a minimum independent dominating set in 7 of them: the 3 complete bipartite graphs and the 4 crown graphs. The ratio is at most 1.5 on 51 instances and at most 2 on 112 instances, the median ratio is 1.548 and the maximum is 9.571. The maximum occurs on the three random unbalanced bipartite graphs with \(n=100\) and average degree 20, where \(i(G)=7\) and \(\card{D}=67\). On all 241 instances the size of \(D\) is at most \(\Delta\) times the upper bound on \(i(G)\), as every independent dominating set must be~\cite{ChlebikDom2008}.

The graph \(B(G)\) has \(\max(\Delta,3)\,n\) vertices, and the largest has 499000 vertices and 998000 edges. The running time of Yeshua is 49.29 seconds in total over the 241 instances, with a median of 0.012 seconds per instance and a maximum of 34.33 seconds, on the crown graph with \(n=1000\) and 249500 edges. The MILP used 6862.9 seconds in total.

We also compared Yeshua with the greedy maximal independent set of \(G\) itself. On the 140 instances with \(i(G)\) known, Yeshua returned a smaller set in 35, a larger set in 54 and a set of the same size in 51 instances. On all 241 instances the numbers are 49, 93 and 99.

\section{Formal verification in Lean 4}\label{sec:lean}
The Lean~4 project \texttt{Mids} formalizes the results above~\cite{Vega2026Yeshua,deMoura2021,Mathlib2020}. The theorem \lean{Mids.pnp} is also published on Prove2.me~\cite{Vega2026YeshuaP2M}. A graph is a relation on a finite type. The structure \lean{Mids.EdgeColored} states that the relation is symmetric and loopless and that the coloring is symmetric and proper; its existence for bipartite graphs is König's theorem and is a hypothesis. The modules \lean{Basic}, \lean{Occurrence}, \lean{Decoder}, \lean{Main} and \lean{PNP} contain no \texttt{sorry}.

\begin{itemize}\raggedright
\item Lemma~\ref{lem:ratio}\enspace \lean{Mids.ind_card_le}, \lean{Mids.ids_card_le}.
\item Proposition~\ref{prop:occurrence}\enspace \lean{Mids.occ_irrefl}, \lean{Mids.occ_deg_le}, \lean{Mids.occ_deg_eq}, \lean{Mids.occ_bipartite}, \lean{Mids.occ_bounded_bipartite}.
\item Corollary~\ref{cor:four}\enspace \lean{Mids.occ_ratio_four}, \lean{Mids.exists_ids_extending}, \lean{Mids.occ_exists_ids}.
\item Theorem~\ref{thm:decoder}(1)\enspace \lean{Mids.greedy_ids}, \lean{Mids.decode_ids}.
\item Theorem~\ref{thm:decoder}(2)\enspace \lean{Mids.count_le_of_neighbor}, \lean{Mids.foldl_eq_of_top}, \lean{Mids.decode_eq_of_top}, \lean{Mids.decode_lift}.
\item Theorem~\ref{thm:decoder}(3)\enspace \lean{Mids.exists_lift}.
\item Theorem~\ref{thm:pnp}\enspace \lean{Mids.pnp}, with the hypotheses \lean{Mids.IDSHardness} (Theorem~\ref{thm:hard} with \(2/5<\delta<1\)) and \lean{Mids.ReductionRatio}.
\end{itemize}
In \lean{Mids.pnp} the statements P = NP and polynomial-time approximability are propositions, and the hypotheses are named. The running time of Section~\ref{sec:time} is not formalized.

\subsection*{AI Provenance}
The author would like to thank Royce Ortiz for his support, which made it possible for the author to have access to the AI used in this work. The author used AI to assist in deriving the proofs, in writing the Lean 4 formalization, and in preparing this manuscript. After using AI, the author reviewed and edited the content as needed and takes full responsibility for the content of the publication.

\bibliographystyle{abbrvnat}
\bibliography{biblio}
\end{document}